\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Expected choices in the adversarial multi-choice min prophet problem},pdfauthor={Joshua Wicoff},pdfsubject={A negative answer to Question 1 of Azar, Biran and Fiat}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}Expected choices in the adversarial\\[3pt]multi-choice min prophet problem\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}A constant competitive ratio can require almost every offer to be selected, even when each has just two possible prices and the arrival order is announced. This answers the first open question of Azar, Biran and Fiat in the negative. We determine the worst expected budget up to absolute factors jointly in the horizon, the competitive ratio and the ratio of the least individual mean to the mean minimum. On the original capped power laws we obtain the sharper count \(n-\ln n+O_C((\ln n)^2/n)\).\par\endgroup

\sect{1}{The last low price}
Let \(X_1,\ldots,X_n\) be independent, almost surely finite nonnegative prices with known laws, seen in a fixed adversarial order. A policy must accept or reject each observed price immediately. It accepts \(N\ge1\) prices almost surely and pays their minimum \(Y\). Its random bits are independent of the prices. Write
\[
 Z=\min_i X_i,\quad z=\E Z,\quad m=\min_i\E X_i,\quad M=m/z .
\]
Assume \(0<z\le m<\infty\). We require \(\E Y\le Cz\). Upper bounds allow recognition of a designated least-mean variable when it arrives, without advance knowledge of the permutation. Lower bounds allow even the permutation to be known.

Azar, Biran and Fiat [1, \S\S3,7] prove an \(\Omega(n/\ln n)\) lower bound. They ask if some constant \(C\) permits \(O(\min\{\ln\ln M,n/\ln n\})\) choices in expectation. The following example rules out even the second budget alone.

\lead{Theorem 1}For every \(n\ge2\) there is an instance with \(\ln\ln M\sim\ln n\) along the family on which every \(C\)-competitive policy, \(C\ge1\), satisfies
\[
 \E N\ \ge\ n-\frac Cn-\frac{C-1}{n^2-1}.
\]
\lead{Proof}Fix \(0<q<1\), put \(p=1-q\), \(x_i=q^{i-n}\) for \(0\le i\le n\), and \(H=x_0\). At step \(i\ge1\) the offer is \(x_i\) with probability \(p\), and \(H\) otherwise. Each possible last low price contributes \(p q^{n-i}x_i=p\) to \(z\), and the all-high event contributes one. Thus
\[
 z=1+np,\qquad m=p+q^{1-n}.
\]
Let \(D_i\) mean that the policy skips a low price at \(i\). If all subsequent offers are high, the loss is at least \(x_{i-1}-x_i\). These events with their suffix conditions are disjoint, and the suffix is independent of \(D_i\). Consequently
\[
 (C-1)z\ \ge\ \E(Y-Z)\ \ge\ \frac pq\sum_i\Prob(D_i)
 \ \ge\ \frac pq (np-\E N).
\]
\newpage
Rearranging gives the useful general inequality
\begin{equation}
 \E N\ge n(1-Cq)-(C-1)q/p . \tag{1}
\end{equation}
Taking \(q=n^{-2}\) proves the claim since \(\ln M\sim2n\ln n\). \fin

In fact \(\Prob(N<n)\le\E(n-N)\), so accepting every offer is typical on this input. At fixed \(n\ge2\) the supremum of the necessary expected count over unrestricted \(M\) is \(n\), by letting \(q\downarrow0\).

\sect{2}{A uniform tradeoff}
For a class of instances let its budget be the smallest uniform expected count, interpreted as an infimum, sufficient for \(C\)-competitiveness with the distributional information above. The estimates also apply to the supremum of the separate instance optima.

\lead{Theorem 2}For \(n\ge2,\ C>1,\ 1\le R<\infty\), put
\[
 S=\max\{1,(R-1)/(C-1)\},\quad r=\frac{\ln S}{\ln(1+C)},\quad D=\min\{n,1+r\}.
\]
For each of the classes \(M=R\) and \(M\le R\) the budget lies in \([D/6,4D]\). For \(R\le C\) it is one. In particular, at fixed \(C>1\) the order is \(\min\{n,1+\ln R\}\).

\lead{Lower bound}We realize the exact parameter. For \(R=1\) use equal constants. For every \(R>1\) two active prices in the family of Section 1 suffice for realizability, since \(m/z\) varies continuously with \(q\), tending to one and infinity at opposite ends. Pad by deterministic \(H\)'s at the end if needed. Such padding changes neither mean and the last-low proof still applies to the active offers.

Set \(q_0=1/(4C)\) and \(k=\min\{n,1+\lfloor\ln S/\ln(4C)\rfloor\}\). The inequality \(4C\le(1+C)^2\) gives
\(k\ge\min\{n,\max(1,r/2)\}\ge D/3\). If \(k=1\), the obligatory choice suffices. Otherwise \(R>C\). Use \(k\) active offers and denote their means at \(q_0\) by \(m_0,z_0\).
If \(m_0/z_0\le R\), decrease \(q\) to attain \(R\). By (1),
\(\E N\ge 3k/4-1/3\ge k/2\).

If \(m_0/z_0>R\), add \(d=(m_0-Rz_0)/(R-1)\) to every price, including the padding. The ratio becomes \(R\) and all loss gaps stay the same. Since \(q_0^{1-k}\le S\),
\[
 (C-1)(z_0+d)=(m_0-z_0)/S\le q_0^{1-k}/S\le1 .
\]
The disjoint losses now give \(\E N\ge k(1-q_0)-q_0/(1-q_0)\ge k/2\), as required.

\newpage
\lead{Upper bound near one}Take just a least-mean offer \(j\) if \(R\le C\). Otherwise set \(\lambda=\ln S\). If \(\lambda\ge n-1\), take everything. In the remaining case, always take \(j\) and mark the other offers below a common threshold \(t\), splitting ties independently with a common probability so the expected mark count is \(\lambda\). This is possible by taking the \(\lambda\)-quantile of the sum of the other distribution measures, whose total mass is \(n-1\). Take all marks.

Write \(U=\min_{i\ne j}X_i\), and let \(F\) be the event of no mark. Then \(\Prob(F)\le e^{-\lambda}\) by independence. If there is a mark, some minimizer of the other prices is marked. For \(h(u)=\E (X_j-u)_+\), independence of \(X_j\) gives
\[
 \E(Y-Z)=\E[h(U)\mathbf1_F]\le \Prob(F)\E h(U)
 \le (m-z)/S\le(C-1)z .
\]
Indeed \(h\) is decreasing, with \(U\ge t\) on \(F\) and \(U\le t\) off \(F\). For \(C\le2\) the expected count is at most \(\min(n,1+\ln S)\le 4D\).
The threshold analysis in [1, \S4] already gives logarithmic dependence on \(M\) at constant competition if all hits and a backup are counted before using random order. The excess estimate above replaces a charge of \(m\) by \(m-z\).

\lead{Upper bound for larger ratios}Put \(b=(1+C)/2\) and \(g(t)=\E\min(t,X_j)\), including \(g(\infty)=m\). Before \(j\) maintain the least accepted value \(A\), initially \(\infty\). Accept \(x\) exactly when
\[
 g(x)+z\le (g(A)+z)/b.
\]
At \(j\) accept if the holding is empty or improves, giving \(W=\min(A,X_j)\). Afterwards use the same test with \(g\) replaced by the identity and \(A\) by the current holding.

Let \(B,Q\) be the minima before and after \(j\), respectively, with empty minimum \(\infty\). Looking at acceptance or rejection of a minimizing offer in each part gives \(g(A)+z\le b(g(B)+z)\) at the end of the first part and \(Y+z\le b(Q+z)\). Condition on all prices except \(X_j\). Since \(Y\le W\le X_j\), the conditional mean of \(Y+z\) is at most both \(g(A)+z\) and \(b(g(Q)+z)\). It is thus at most \(b(\min(g(B),g(Q))+z)\), whose expectation is \(2bz\).

Each acceptance outside \(j\) divides the relevant potential by at least \(b\). The counts before and after \(j\) are at most
\[
 \log_b\frac{m+z}{g(A)+z}\quad\text{and}\quad \log_b\frac{W+z}{z}.
\]
Conditional Jensen replaces \(W\) by \(g(A)\) in the second bound in expectation. Hence \(\E N\le 1+\log_b(1+M)\). For \(C\ge2\), \(b^3\ge1+C\) and \(1+R\le(1+C)S\), giving at most \(4+3r\) choices in expectation, also capped by \(n\). \fin

\newpage
\sect{3}{How many choices do the original power laws require?}
Take the instance of [1, \S3] in its stated order. Put \(L=n^{2n}\), \(H=e^L\), \(a_k=n^{2k}/L\) for \(k<n\), and choose \(a_n\) so the sum is one. Write \(s_k=\sum_{i\le k}a_i\), \(s_0=0\). The independent prices have survival \(x^{-a_k}\) on \(1\le x<H\) and are capped at \(H\). Thus \(z=1+L\).

\lead{Theorem 3}For fixed \(C>1\) the infimum of the expected counts on this instance is
\(n-\ln n+O_C((\ln n)^2/n)\).

\lead{Necessary choices}Write \(U_k=\min_{i>k}X_i\), with \(U_n=\infty\). For all \(k\),
\(s_{k-1}/a_k\le1/(n^2-2)\) by geometric summation, including \(k=n\) since \(s_{n-1}\le1/(n^2-1)\). Put
\[
 t_k=(2k+2)\ln n/a_k,\quad T_k=e^{t_k},\quad R_k=e^{t_k-1/a_k}.
\]
For large \(n\), \(1<R_k<T_k<H\) since \((2k+2)\ln n<La_k\) uniformly. Let \(D_k\) mean that \(k\) is skipped, every earlier price exceeds \(T_k\) and \(X_k\le R_k\). Charge \(\mathbf1_{D_k}(\min(T_k,U_k)-R_k)_+\). A positive charge identifies its index as the unique minimum and is at most the loss. Their sum is therefore at most \(Y-Z\). By suffix independence its \(k\)-th expected term is
\[
 \Prob(D_k)\int_{R_k}^{T_k}x^{s_k-1}\,dx
 =\Prob(D_k)\frac{e^{s_kt_k}(1-e^{-s_k/a_k})}{s_k}
 \ge\Prob(D_k)(1-e^{-1})n^2 L/2 ,
\]
using \(s_k\le2a_k\le2n^{2k}/L\). Thus \(\sum_k\Prob(D_k)=O_C(n^{-2})\). Other skips have total expected count at most
\[
 \sum_{k=1}^n(s_{k-1}t_k+e n^{-2k-2})
 \le\frac{(n^2+3n)\ln n}{n^2-2}+\frac{e}{n^2(n^2-1)} .
\]

\lead{Sufficient choices}Accept \(1,n\). For \(2\le k<n\) skip exactly if \(k-1\) was accepted and \(X_{k-1}\le e^{u_k}\), where \(u_k=(2k-2)\ln n/a_k\). These price tests are independent, with probabilities \(1-e^{-v_k}\), \(v_k=(2k-2)\ln n/n^2\). Their sum is \(\ln n+O((\ln n)^2/n)\) by summing \(v_k\) and bounding the error by \(\sum v_k^2/2\). A suppressed skip requires two adjacent successful tests, of total probability sum \(O(\sum v_k^2)\).

Delete skipped offers from the full list in increasing index order. Each increase of the minimum is bounded by \(\min(e^{u_k},U_k)\) since the preceding offer remains. The latter has mean \(1+(e^{s_ku_k}-1)/s_k\le1+2L/n^2\) for large \(n\), using \(s_k/a_k\le1+1/(n^2-2)\). Thus the excess divided by \(z\) is \(O(1/n)\), sufficient for fixed \(C>1\). \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\refitem{1}Y. Azar, I. Biran and A. Fiat. \href{https://doi.org/10.4230/LIPIcs.ESA.2026.55}{Multi Choice Min Prophet}. \emph{ESA 2026}, LIPIcs 388, article 55. Extended version \href{https://arxiv.org/abs/2607.05085v1}{arXiv:2607.05085v1}.
\par\endgroup
\end{document}